\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={Graphic counterexamples to Chow's rectangular basis conjecture up to width \(n-2\)}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Graphic counterexamples to Chow's conjecture]{Graphic counterexamples to Chow's rectangular basis conjecture up to width \(n-2\)}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
For every \(n\ge4\) and \(2\le b\le n-2\), we construct a multigraph
whose edges can be partitioned both into \(b\) spanning trees and into
\(n\) colour classes, each a forest of size \(b\). No partition into
\(b\) rainbow spanning trees exists. The obstruction lives on four
vertices. A tight induced subgraph forces its contraction in every
tree, and a count of the colours determines which edges can be used
together after contraction. At width \(n-2\) all but two of the trees
in an ordinary decomposition can already be rainbow.
\end{abstract}
\maketitle

\section{The rectangular question}

Colour the edges of a graph so that each colour class is a forest.
Suppose that the edges split into \(b\) spanning trees, that there are
\(n\) colours on \(n+1\) vertices, and that each colour occurs \(b\)
times. Can one choose the trees so that each contains every colour?

When \(b=n\), the colour classes are themselves spanning trees. This is
the graphic case of Rota's basis conjecture. Chow~\cite{Chow} reduced
the basis conjecture to a question about three bases.
Harvey, Kir\'aly and Lau~\cite[Conjecture 1.3 and Theorem 1.5]{HKL}
formulated the rectangular problem for matroids and gave counterexamples
for \(2\le b\le n/3\). The usual two-tree obstruction is the complete
graph on four vertices with opposite edges paired. We show how to keep
this obstruction as the width approaches the rank.

\begin{theorem}\label{thm:chow}
For every \(n\ge4\) and \(2\le b\le n-2\), there is a connected
loopless multigraph on \(n+1\) vertices whose edges admit both of the
following partitions.
\begin{enumerate}
\item a partition into \(b\) spanning trees,
\item a partition into \(n\) forests of size \(b\), called colours.
\end{enumerate}
No partition into \(b\) spanning trees is rainbow with respect to the
second partition.
\end{theorem}

The examples use parallel edges. Edge copies remain distinct throughout.
The construction leaves open the adjacent width \(b=n-1\).

\section{The four-vertex obstruction}

Write \(ij\) for an edge with ends \(i,j\). On vertices \(0,1,2,3\)
take the following three groups, where the integer before a dot
indicates multiplicity:
\[
\begin{array}{c|cc}
 A &(b-1)\cdot 01 &23\\
 B &(b-1)\cdot 02 &13\\
 C &(b-1)\cdot 03 &12 .
\end{array}
\]
Each spanning tree taking one edge from each group is a star.
Indeed, the only other shape is a path of length three, whose end
edges are opposite and hence in the same group. A star uses either
zero or two edges of the triangle on \(1,2,3\). Its three edges can
therefore never be exhausted by trees of this kind.

Without the group constraint there is a decomposition. Use \(b-2\)
stars centred at \(0\), then the paths
\[
 \{23,01,02\},\qquad \{13,12,03\}.
\]
The difficulty in using these groups as colours is that a forest
cannot contain two parallel spokes. We separate the ends at \(0\)
and distribute group \(B\) over several colours. The sizes of the
other colours will force one edge of \(B\) into each tree.

\section{Lifting the obstruction}

\begin{proof}[Proof of Theorem~\ref{thm:chow}]
Replace \(0\) by a set \(W\) of \(n-2\) vertices. Choose a tree on
\(W\), put \(r=n-3\), and take \(b\) copies of each of its \(r\)
edges. Call these the internal edges. For each \(i=1,2,3\), attach
the \(b-1\) spokes of type \(0i\) to distinct vertices of \(W\).
Retain the triangle on \(1,2,3\). The resulting graph admits an
ordinary decomposition by giving each of the \(b\) quotient trees
above one copy of the tree on \(W\).

Keep \(A\) and \(C\) as two colours. Each is a star together with a
disjoint edge. Give each of the \(b\) edges in \(B\) its own colour
and complete that colour with \(b-1\) internal edges. Give each of
the remaining \(n-b-2\) colours \(b\) internal edges. This uses
\[
 b(b-1)+(n-b-2)b=br
\]
internal edges. To carry out the assignment, list the \(r\) edges
of the tree on \(W\) in a fixed order, repeat the list \(b\) times
with fresh copies, and cut the resulting list into successive pieces
of the required lengths. Every piece has length at most \(r\):
\(b-1\le r\), and pieces of length \(b\) occur only if \(b\le n-3\).
Thus no piece repeats an edge of the underlying tree. Adding a single
edge of \(B\) to such a piece cannot create a cycle. All colour
classes are forests.

Suppose a rainbow decomposition existed. Each tree contains at most
\(r\) internal edges, and their total is \(br\). Hence every tree
spans \(W\) internally. Of its \(r\) internal edges, \(n-b-2\) come
from purely internal colours. The remaining \(b-1\) come from the
\(b\) colours associated with \(B\). The one remaining colour of this
type must supply an exterior edge. Contracting \(W\) in each tree
therefore gives a spanning tree taking one edge each from \(A,B,C\).
The parity obstruction proves the theorem.
\end{proof}

\section{An obstruction with two exceptional trees}

\begin{proposition}
At \(b=n-2\) the examples admit a decomposition in which precisely
two trees fail to be rainbow. Moreover, there are \(n\) spanning
trees on \(n+1\) vertices, regarded as colour classes, for which
two prescribed edge-disjoint rainbow spanning trees cannot be
extended to a full rainbow decomposition.
\end{proposition}

\begin{proof}
Now \(r=b-1\). Each colour associated with \(B\) contains one copy
of every internal edge type. In the displayed ordinary decomposition
each quotient tree contains exactly one edge of \(B\). Index the trees
and the colours of type \(B\) by \(\mathbb Z/b\mathbb Z\) so that the
exterior edge of colour \(i\) goes to tree \(i\). Index the internal
edge types by the nonzero residues. Give tree \(j\) the internal edge
of type \(j-i\) from colour \(i\) for each \(i\ne j\). This uses every
copy exactly once. The stars are rainbow. The two paths respectively
take two edges of \(A\) and two of \(C\).

To obtain the second assertion, adjoin two more trees, building each
in turn. Visit each colour once, adding one fresh edge to that colour
and to the current new tree. At each visit both forests have fewer
than \(n\) edges. There is an edge joining different components in
both forests. Indeed, the edges crossing the component partition of the
first forest form a connected complete multipartite graph, so they
cannot all lie within components of the second. Parallel copies are
allowed. Each colour ends as a spanning tree, and the two new trees
are rainbow. Once these two are prescribed, the remaining edges are
exactly those of Theorem~\ref{thm:chow}.
\end{proof}

The last assertion concerns extension of a specified pair. Allowing
those two trees to change restores the freedom present in Rota's
original question.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup

\end{document}